\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}

\title{A Lower Bound of $1.69625$ for Randomized Online Scheduling\\of Equal-Length Intervals}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Jobs of unit length with arbitrary weights are released online on one machine; each job must be started at its release or is lost, the running job may be aborted and then earns nothing, and the objective is the completed weight. We show that every randomized algorithm (against an oblivious adversary) has competitive ratio at least $1.69625$ (exactly $1.6962585\ldots$), which improves the previous lower bound $1+\ln2+10^{-6}=1.693148$. The proof reduces the problem to a linear program over a finite tree of release patterns, with a shortfall constraint at the end time of every job, and two exact rational certificates whose lines in the shortfall parameter $s$ cross at $s=0.518739$ with $c=1.6962585$.
\end{abstract}

\section{Model and result}

As in \cite{G26}: jobs of unit length, each with a release time $r\ge0$ and a weight $w\ge0$, arrive online on one machine; a job must be started at its release or lost, the running job may be aborted (then it earns nothing), and only completed jobs earn their weight. A randomized algorithm has ratio at most $c$ if, on every input fixed in advance, its expected completed weight is at least $1/c$ times the weight of every set of pairwise non-conflicting jobs. A job ends one unit of time after its release.

\paragraph{Previous best bounds.} The previous lower bound is $1+\ln2+10^{-6}=1.693148$ \cite{G26}. The best ratio known to be achievable is $29258/15279<1.915$ \cite{G26}; the optimal ratio is not determined.

\begin{theorem}\label{thm:main}
Every randomized online algorithm for scheduling unit-length weighted intervals has competitive ratio at least $1.69625$.
\end{theorem}

\paragraph{Scope.} Lower bound only; the upper bound is not improved. The reduction below is a paper proof; the certificate is checked in exact arithmetic by two independent programs.

\section{The argument}

Suppose an algorithm has ratio $c$. Multiply all its probabilities by $c$ (``scaled'' probabilities): at any time the scaled probabilities of the running jobs add up to at most $c$, and at the end of every input the scaled expected completed weight is at least the optimum.

\paragraph{1. The shortfall.} At a time, the shortfall is the optimum of the jobs that have ended minus the scaled expected weight completed so far. Let $s$ be the least number such that the shortfall is at most $s\,x$ at every time and for every input, whenever all jobs that have not ended have weight at most $x$. Stopping the input at any time gives $0\le s\le c$. The supremum defining $s$ need not be attained; a tiny slack $\varepsilon$ is carried and disappears in the finite linear program.

\paragraph{2. The start.} All weights can be multiplied by a constant, so we may take a time at which the shortfall is at least $(s-\varepsilon)x$ with $x=1$. The jobs that are alive then have weight at most $1$: pool them into one job of weight $1$ whose mass is at most $c$ and which earns no credit in the optimum. This only helps the algorithm.

\paragraph{3. The tree.} From that time, release a finite tree of the words of \cite{G26}: a word is a sequence of pairs $(d_i,m_i)$ with $0\le d_1\le d_2\le\dots$ and $d_i<i$, standing for an input with weights $m_i$ in which exactly the first $d_i$ jobs have ended when job $i$ is released; the optimum of the first $i$ jobs is $F_i=\max(F_{i-1},F_{d_i}+m_i)$. Every word is realized by release times chosen strictly between $\max(t_{i-1},t_{d_i}+1)$ and $t_{d_i+1}+1$ (no upper limit if $d_i=i-1$); the interval is never empty and depends only on the prefix, so words can share variables. The first (pooled) job takes the role of an old job; new jobs with $d=0$ are released before the first old job ends.

\paragraph{4. The constraints.} With $h_{u,j}$ the scaled probability that job $j$ is running or completed after the word $u$, for every word $u$ of length $i$:
\begin{itemize}
\item $h_{u,j}\le h_{u',j}$ for $j<i$ ($u'$ is $u$ without its last pair);
\item the running probabilities add up to at most $c$;
\item the scaled expected weight is at least the optimum: $\sum_jm_jh_{u,j}-s\ge F_i$ (the old job earns no credit);
\item and the constraint that is new here: for every end time $e$ ($d_i\le e<i$, $e\ge1$), when exactly the jobs $1,\dots,e$ have ended and $x$ is the largest weight among the jobs $e+1,\dots,i$, the shortfall is at most $s\,x$:
\[
\sum_{j\le e}m_jh_{u,j}+(x-1)\,s\ \ge\ F_e .
\]
This row is the definition of $s$ applied at the end time of job $e$, which makes small trees strong.
\end{itemize}

\paragraph{5. The lines.} A nonnegative combination of these rows together with $0\le h\le c$ gives, for every $s$ (no sign assumption), a line $c\ge A+B\,s$. Two certificates:
\[
c\ge1.71706531-0.04011030\,s\quad(26{,}502\text{ multipliers, words of up to }92\text{ jobs}),
\]
\[
c\ge1.65359821+0.08223844\,s\quad(28{,}175\text{ multipliers}).
\]
The slopes have opposite signs, so the larger line is at least the crossing value for every $s$; the lines cross at $s=0.518739$, where $c=1.6962585$. This proves Theorem~\ref{thm:main}.

\section{Verification}

The two certificates (\texttt{cert\_a.json.gz}, \texttt{cert\_b.json.gz}) and the checking programs are in the repository \url{https://github.com/ssenge/LAIF} under \texttt{laif/online-interval-scheduling-lower-bound}. The first program (standard library, exact fractions, about $15$ seconds) prints both lines, the crossing and the exact test $c\ge1.696$. The second program shares no code with the first: it turns every word into explicit release times, computes ended and alive sets, frozen variables and optima from those times in integer arithmetic, and reports zero violations for both files (it also detects a damaged certificate). In the multipliers a few positive leftover coefficients of size about $10^{-6}$ from rounding are charged with $h\le c$.

\section{Remark on the true value}

Linear programs over the same words with weights $2^{k/n}$ give at the best $s$ the values $1.6728$ ($n=6$), $1.6909$ ($n=12$) and $1.6974$ ($n=24$), above the single-cluster values $1.6546$, $1.6735$ and $1.6832$ (which tend to $1+\ln2$). The certified lines use weights $2^{k/24}$; larger trees were not solved. No bound beyond $1.69625$ is claimed.

The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{G26} P.~Graham. The best randomized ratio for scheduling equal-length intervals online is below 2. Hexagon 2612.06724, 2026 (also Zenodo 25579780).
\end{thebibliography}
\end{document}